\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[width=152mm,height=235mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{marine}{RGB}{26,71,102}
\hypersetup{colorlinks=true,allcolors=marine,pdftitle={CGI 90 — How Many Observations Separate the Sheets of a Complex Root Tower? Sharp Thresholds and Divisibility Chains},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{example}[theorem]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}

\newcommand{\R}{\mathbb R}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\pr}{\mathcal P}
\newcommand{\HH}{\mathcal H}
\newcommand{\KK}{\mathcal K}
\newcommand{\ww}{\mathbf w}
\newcommand{\ii}{\mathrm i}
\newcommand{\OO}{\mathcal O}
\newcommand{\UU}{\mathcal U}
\newcommand{\Zh}{\widehat{\Z}}

\numberwithin{equation}{section}
\title[CGI 90 --- Sheet separation on complex root towers]{CGI 90 --- How Many Observations Separate the
Sheets of a Complex Root Tower? Sharp Thresholds and Divisibility Chains}
\author{Rui Hao}\date{}
\dedicatory{\upshape This is the ninetieth paper in the series \emph{Complex Geometry of Integers}.}
\subjclass[2020]{Primary 30D35, 14H30. Secondary 30D20, 14H05}
\keywords{Compatible roots, finite descent, projected zeros, sheet separation, cyclic covers}
\begin{document}
\begin{abstract}
A monic polynomial varies holomorphically along the logarithmic
leaves of a tower of compatible roots. We determine when its
coefficients depend on finitely many root coordinates and which
sheets of a finite cover its values can distinguish. Under an
exponential growth bound and compactness of the translates on
the imaginary axis, local finiteness of the projected hits of
$2d$ distinct targets forces periodicity for a monic polynomial
of degree $d$. This bound is sharp on finite branched covers.
The proof gives an algebraic independence criterion for translates.
For polynomials avoiding the integers or the Gaussian integers
off an exceptional set, growth bounds on that set imply the
required analytic estimates. The accessible functions then form
an explicit filtration of the direct image of the cover. For
splitting degrees in arithmetic progression, its jumps form a
divisibility chain. We determine the corresponding strata in
the space of algebra laws.
\end{abstract}
\maketitle

\section{Finite levels and projected zeros}

Fix a nonzero complex number $w$ and choose a compatible root
$w_m$ of every order $m$, so $w_1=w$ and $w_j=w_m^{m/j}$ for
$j\mid m$. A point $x$ of a finite cover over $w$ adds a separate
choice. A polynomial observation can depend on both $x$ and
the entire sequence of roots. We study the information it
retains about each choice.

Consider two cyclic covers of degree four. Take the smooth projective
models of
\[
 y^4=A(w),\qquad y^4=B(w)C(w)^2,
\]
where $A,B,C$ are pairwise coprime squarefree polynomials of degrees
$4,2,3$, respectively, with nonzero constant terms. Both covers are
unramified at zero and infinity and have the same splitting degrees
$0,-1,-2,-3$. Fix the entire root sequence at an ordinary base
point away from the zeros of $ABC$. On the first cover a function
with at most a simple pole over infinity, namely $y$, distinguishes
all four values $y,\ii y,-y,-\ii y$. On the second cover the only new
function at that pole bound, up to scaling and addition of base
functions, is $y^2/C$. It sees two pairs, $\{y,-y\}$ and
$\{\ii y,-\ii y\}$. A double pole allows $y$ itself
(Example~\ref{ex:four}).

How many exceptional base values must we allow to distinguish the
sheets by a scalar observation avoiding the integers? Remove the
nonzero integer base values for free and choose a locally finite
set of extra deletions outside the unit disk. If $N(R)$ counts these
extra deletions up to radius $R$, measure their growth by
$\limsup_{R\to\infty}\log(1+N(R))/\log R$. The least exponent
permitting full generic separation is $1$ on the first cover and
$2$ on the second. Theorem~\ref{t:cost} explains how to shift and
scale the separating functions and choose the extra deletions.

At degree one million the minimum exponents can differ by a factor
of $500{,}000$. Keep the cyclic group and the splitting degrees
$-j$ for $0\le j<10^6$ fixed. Theorem~\ref{t:fil} realizes both
chains of successive field degrees
\[
  1\mid 1{,}000{,}000
  \qquad\text{and}\qquad
  1\mid 500{,}000\mid 1{,}000{,}000.
\]
For the same scalar problem Corollary~\ref{c:cost} gives the
penultimate degree as the minimum growth exponent, respectively
$1$ and $500{,}000$. Each construction uses one scalar observation.

CGI~86 \cite{H86} separates the compatible root choices in a fiber
by two continuous, leafwise holomorphic coordinates. CGI~87
\cite{H87} studies how omitted values can force descent to a
finite root level. Here we also ask which sheets remain
distinguishable once all root choices are held fixed.

The proof has two steps. First, restriction to a logarithmic leaf
turns dependence on a finite root level into periodicity under an
integer shift. We obtain periodicity by testing the projected zeros
of a polynomial at finitely many values
(Corollary~\ref{targets}). In the lattice problem a growth
argument supplies the hypotheses of this test directly on the
logarithmic cover (Proposition~\ref{p:finite}). Second, at a finite
level the remaining dependence on $x$ is governed by pole orders.
Theorem~\ref{t:cost} converts the two growth exponents of the
exceptional set into an exact bound on the accessible summands
of the direct image. Theorems~\ref{t:fil} and~\ref{t:geometry}
describe the fields they generate for arithmetic splitting.

\subsection{The translate dichotomy}

For an entire function $f$ consider the set
\[
                   \pr(f)=\{e^z:f(z)=0\}.
\]
Suppose that every compact annulus in $\C^*$ contains only
finitely many of these points. This condition leaves the zeros
on different logarithmic lifts of a point largely unspecified.
For example, if $m_k=(k+1)!$, the entire function
\begin{equation}\label{example}
               f(z)=\prod_{k\ge1}(1+2^{-k}e^{z/m_k})
\end{equation}
has a single progression of zeros of step $2\pi\ii m_k$ over
each point $(-2^k)^{m_k}$. No common nonzero vertical translation
preserves its divisor. Our first result gives algebraic
independence of all its integer translates by $2\pi\ii$.

We work on a connected Riemann surface $Y$ with a proper finite
holomorphic map $p:Y\to\C$ and an automorphism $\tau$ satisfying
\[
            p\circ\tau=p+2\pi\ii,\qquad w=\exp p,\qquad
            Tf=f\circ\tau .
\]
No bound on the branch set is imposed. Write $Y_x$ for the
inverse image under $p$ of the vertical line of real part $x$.
Let $\HH$ consist of the nonzero holomorphic functions $f$ on $Y$
such that
\begin{enumerate}
\item $|f|\le A\exp(B|\re p|)$ for some $A,B>0$,
\item $\{T^nf|_{Y_0}:n\in\Z\}$ is relatively compact in the
uniform norm,
\item $\pr(f)=\{w(y):f(y)=0\}$ is locally finite in $\C^*$.
\end{enumerate}
For $Y=\C$ and $p(z)=z$, the first two conditions hold for an
entire function of exponential type whose restriction to the
imaginary axis is Bohr almost periodic. Indeed boundedness on
the axis gives the first estimate by the Phragm\'en--Lindel\"of
principle in the four quadrants, applied to $f(z)e^{\mp Bz}$
on the right and left respectively, with $B$ larger than the type.

\begin{theorem}\label{main}
For $f\in\HH$ exactly one of the following holds.
\begin{enumerate}
\item The set $\pr(f)$ is finite. There are $m\ge1$ and
$|\eta|=1$ such that $T^mf=\eta f$.
\item The set $\pr(f)$ is infinite. The family
$(T^nf)_{n\in\Z}$ is algebraically independent over $\C(w)$.
\end{enumerate}
\end{theorem}

Throughout, an integer period $m$ means invariance under $T^m$
for a positive integer $m$. The scalar in the first case need not be a root of unity,
as $f=e^{\sqrt2\,p}$ shows. On the plane, the theorem classifies the
members of $\HH$ that solve a nonzero polynomial difference
equation over $\C(e^z)$. They are exactly
\[
 e^{\alpha z}P(e^{z/m}),\qquad \alpha\in\R,\quad m\ge1,\quad
 0\ne P\in\C[t,t^{-1}].
\]
Indeed choose $\alpha$ with $e^{2\pi\ii m\alpha}=\eta$ and
remove the exponential factor. The remaining periodic function
descends to $\C^*$ with at most poles at zero and infinity, by
the growth bound. Conversely each displayed function satisfies
the first case and a linear shift equation.

The second case permits arbitrarily
slow growth of the number of projected zeros. In
\eqref{example} one may replace $2^k$ by any increasing sequence
$b_k\ge 2^k$. The product converges uniformly on every closed
vertical strip, and its modulus is at most
\[
            \prod_k(1+1/b_k)\exp\left(\max(0,\re z)
                                  \sum_k 1/m_k\right).
\]
The partial products have integer periods, so the uniform compactness
condition holds. The numbers $b_k^{m_k}$ can be taken as large
as desired.

We shall use the following version of Borel's lemma. A minimal
dependence means that every proper subfamily is linearly
independent over $\C$.
\begin{theorem}\label{borel}
If $g_1,\ldots,g_s\in\HH$ are minimally dependent over $\C$,
there is a single $m\ge1$ such that
\[
                   T^m(g_i/g_j)=g_i/g_j\qquad(1\le i,j\le s).
\]
The ratios are meromorphic functions on $Y$.
\end{theorem}

Halburd, Korhonen and Tohge \cite[Theorem 3.1]{HKT} prove a
difference analogue of Borel's theorem for holomorphic curves
of hyper-order less than one. They assume that coordinate zeros
are forward invariant with multiplicities under a prescribed
shift. Their conclusion groups a linear relation by ratios
periodic under that shift. Here the shift preserving the ratios
is obtained from local finiteness and uniform recurrence.
The coordinate divisors themselves can have no common period,
as multiplication of a constant relation by \eqref{example}
shows. Favorov and Girya \cite[Theorem 2]{FG} decompose pairs of
almost periodic divisors under a discreteness assumption on
their differences and a zero-free substrip hypothesis. A sequence of pairwise
commensurable periods need not have a finite common multiple. The argument below uses linear
dependence to obtain a single period.

\section{Growth and division on the cover}

For a holomorphic function $a$ satisfying the first growth
condition write $\|a\|_x=\sup_{Y_x}|a|$. For $a\not\equiv0$,
$\log\|a\|_x$ is convex by the three-lines theorem. Indeed the
maximum of $\log|a|$ on each fiber of $p$ is subharmonic in
the base variable, first off the branch values and then across
them by local boundedness and the local power map description.
Hence uniform convergence of translates on $Y_0$ implies
uniform convergence on every closed vertical strip by interpolation
of differences on a wider strip. Limits of translates have the
same norm as $a$ on each $Y_x$, since $\tau$ permutes $Y_x$.
In particular a limit of translates of a nonzero function is
nonzero. These observations also hold for finite tuples.

We explain why the ends may be treated as separate half-planes,
even when $p$ has infinitely many branch values modulo translation.
\begin{lemma}\label{ends}
Given finitely many functions satisfying the first growth
condition, one can pass to a connected intermediate finite cover
of $\C$ on which they and all their translates descend, $\tau$
acts, and the real parts of the branch values are bounded.
\end{lemma}
\begin{proof}
Off the branch set of $p$, identify sheets on which the germs
of all the specified functions and all their integer translates
agree in the base variable. Analytic continuation preserves
this equivalence in both directions. The resulting covering is
connected and the shift acts on it. Complete it over each branch
value $b$ by filling a local cycle of length $k$ with the chart
$p'=b+\xi^k$. An original cycle of length $e$ above this cycle
has $k\mid e$, and the map to the new chart is
$\xi=\zeta t^{e/k}$ with $\zeta^k=1$. This gives a surjective
map from $Y$ to the new surface over $\C$. The new projection is
proper since inverse images of compact sets are images of compact
sets. The shift and its inverse extend in these charts. The
functions descend holomorphically by local boundedness.

If the new degree exceeds one, choose finitely many of the
translated functions that separate every pair of sheet germs at
a regular base point. A generic linear combination $a$ separates
all these germs, since each forbidden choice lies in a proper
linear subspace. For the branches $a_i$ on the new cover,
\[
                    D(z)=\prod_{i<j}(a_i(z)-a_j(z))^2
\]
is a nonzero entire function of exponential type. Symmetry
gives single-valuedness, and local boundedness removes the
singularities. All new branch values are zeros of $D$.
Jensen's formula centered at a nonzero value gives $O(R)$
zeros in a disk of radius $R$. The branch values are invariant
under translation by $2\pi\ii$. Each of any fixed finite
selection of distinct orbits contributes $R/\pi+O(1)$ points
as $R\to\infty$. The number of orbits is therefore finite.
\end{proof}

Passing to this cover preserves all norms of the descended
functions, their relations and their projected zero sets.
Over $\re z>a$ and $\re z<-a$, for $a$ sufficiently large,
the new cover is a disjoint union of half-planes on each side.
Take a positive power of the shift fixing each of these sheets.
On any such sheet use the outward coordinate $z$ measured from
the boundary, changing the sign on the left, so $\re z\ge0$.
For a nonzero holomorphic function $g$ on the cover put
\[
 M_g(x)=\sup_{y\in\R}|g(x+\ii y)|,\qquad
 \sigma_g=\lim_{x\to\infty}x^{-1}\log M_g(x)
\]
on that sheet. Under the first growth condition, convexity gives
a finite slope and $M_g(x)\le M_g(0)e^{\sigma_g x}$. The slope
may be negative.

\begin{lemma}\label{divide}
Suppose $g_1,\ldots,g_l$ satisfy the first two conditions for
$\HH$ and are nonzero. Let $h$ be holomorphic, bounded on each
closed vertical strip, and suppose $q=h/\prod_i g_i$ is
holomorphic. If on every end sheet
\[
                |h(z)|\le C\exp\left(\re z\sum_i\sigma_{g_i}\right),
\]
with the slopes on that sheet, then $q$ is constant.
\end{lemma}
\begin{proof}
First $q$ is bounded on any closed vertical strip. Otherwise
move points of unbounded modulus for $q$ into a compact rectangle
by powers of $\tau$. Properness gives a convergent subsequence
of the moved points. The corresponding translates of the
denominator converge along a subsequence to a nonzero function,
by uniform compactness on $Y_0$ and interpolation. In a local
coordinate about the limiting point choose a small circle
avoiding the zeros of this limit. The translated quotients are
uniformly bounded on the circle and then inside it, a
contradiction.

On one end sheet put
\[
 u_i(z)=-\log\frac{|g_i(z)|e^{-\sigma_{g_i}\re z}}{M_{g_i}(0)}.
\]
Each $u_i$ is nonnegative and superharmonic. We claim that
\begin{equation}\label{arc}
     \int_{-\pi/2}^{\pi/2}u_i(Re^{\ii\theta})\cos\theta\,d\theta=o(R).
\end{equation}
The harmonic measure of the circular arc in the right half-disk
has density at $z$ given by reflection of the disk kernel,
\[
 K_R(z,\theta)=\frac{R^2-|z|^2}{2\pi}
 \frac{4R\,\re z\cos\theta}
 {|Re^{\ii\theta}-z|^2|Re^{\ii\theta}+\overline z|^2}.
\]
For $R>2|z|$ the kernel is comparable to $(\re z/R)\cos\theta$
with absolute constants. By comparison,
$\int K_R(z,\theta)u_i(Re^{\ii\theta})\,d\theta\le u_i(z)$.
One can first truncate the arc data, taper them to zero at both
endpoints and pass to the limit by monotone convergence.
The infimum of $u_i(z)/\re z$ is zero by the definition of
$\sigma_{g_i}$, taking values within a factor two of $M_{g_i}(x)$
as $x\to\infty$. Fix such a point before letting $R\to\infty$.
The lower kernel bound proves \eqref{arc}.

Choose $M>0$ bounding $|q|$ on the boundary line. The
subharmonic function $\log^+(|q|/M)$ vanishes there and is
bounded above by a constant plus $\sum_i u_i$ in the half-plane.
The upper kernel bound and \eqref{arc} make its value at any
fixed interior point zero. Thus $q$ is bounded globally.
The coefficients of $\prod_{p(y)=z}(t-q(y))$, with points
counted by local degree, are bounded entire functions by
symmetry and removability. They are constant, so $q$ takes
finitely many values and is constant by connectedness.
\end{proof}

\section{Minimal relations and their ratios}

\begin{proof}[Proof of Theorem~\ref{borel}]
Pass to the cover of Lemma~\ref{ends} for the $g_i$ and let
$S=T^b$ fix each end sheet. Write $g=(g_1,\ldots,g_s)$ and fix
a relation $\sum_i a_i g_i=0$ with all $a_i\ne0$. Suppose no
positive power of $S$ fixes all ratios. Compactness on $Y_0$
gives distinct powers applied to $g$ in pairs $U_k,V_k$ with
$\|U_k-V_k\|_0\to0$, where a tuple is given the maximum norm.
Form the minors
\[
 W_{ij,k}=U_{i,k}V_{j,k}-U_{j,k}V_{i,k},\qquad
 \varepsilon_k=\max_{i,j}\|W_{ij,k}\|_0 .
\]
Then $\varepsilon_k\to0$ and $\varepsilon_k>0$, since vanishing
of every minor on $Y_0$ would give equality of the ratios
identically. Apply the same further power of $S$ to each member
of a pair so that at least half the maximum is reached with
$0\le\operatorname{Im}p\le2\pi b$ on $Y_0$. This changes
neither norm.

After taking a subsequence, $U_k,V_k$ tend uniformly on every
closed vertical strip to the same tuple $G$. The uniform norm
on $Y_0$ of every constant linear combination of $G_i$ equals
that of the corresponding combination of $g_i$. Thus $G$ has
exactly the original relations. Its components have relatively
compact shift orbits there, since the compact orbit closure of
$g$ is shift invariant.

The normalized minors converge on compact sets along a further
subsequence,
\[
                         W_{ij,k}/\varepsilon_k\longrightarrow H_{ij}.
\]
Indeed their norm on $Y_0$ is at most one and on $Y_{\pm R}$
at most $C e^{CR}/\varepsilon_k$. Three-lines interpolation
at $0\le x<R$ gives $(C e^{CR}/\varepsilon_k)^{x/R}$ on
$Y_{\pm x}$. Let $R\to\infty$ for each fixed $k$. The uniform
bound $e^{Cx}$ then allows normal extraction. The compact
set used for the half-maximum ensures that some $H_{ij}\ne0$.

We claim that every $H_{ij}/(G_iG_j)$ is constant.
All zeros of translates of $g_i$ lie in the same locally finite
set $w^{-1}(\pr(g_i))$ on the surface. About any zero of $G_i$
take a small coordinate disk containing no other possible zero,
using Rouch\'e's theorem first to see that the center is an
allowed point. Eventually $U_{i,k}$ and $V_{i,k}$ have exactly
the multiplicity of $G_i$ there. Applying this to both indices,
each term of the minor has at least the sum of the two limiting
orders. This divisibility passes to the limit, including at
branch points.

On any fixed end sheet denote by $\sigma_i$ the slope of $g_i$.
It is also the slope of $G_i$, because $S$ preserves that
sheet and convergence is uniform on its vertical lines. In the
outward coordinate the norm of the normalized minor at $x=R$
is at most $C e^{(\sigma_i+\sigma_j)R}/\varepsilon_k$, while at
$x=0$ it has a uniform bound $C'$ by the preceding global
estimate. Interpolating first and letting $R\to\infty$ at fixed
$k$ gives the bound $C'e^{(\sigma_i+\sigma_j)x}$ for the limit.
Lemma~\ref{divide} now yields
\[
                         H_{ij}=c_{ij}G_iG_j .
\]
For each $j$ the original relation gives
$\sum_i a_iH_{ij}=0$, hence $\sum_i a_i c_{ij}G_i=0$.
Minimality makes the space of relations one-dimensional.
Consequently $c_{ij}$ is independent of $i$ for fixed $j$.
Since $c_{jj}=0$, all the limits vanish, a contradiction.
\end{proof}

\subsection*{Algebraic relations}
Let $\KK$ be the field of meromorphic functions on $Y$ algebraic
over $\C(w)$. For $f_1,\ldots,f_s\in\HH$ and $u\in\Z^s$, write
$f^u=\prod_i f_i^{u_i}$ and put
\[
 \Lambda=\{u\in\Z^s:T^m(f^u)=f^u\ \text{for some }m\ge1\}.
\]

\begin{theorem}\label{rank}
One has $u\in\Lambda$ exactly when $f^u\in\KK$. The lattice
$\Lambda$ is saturated, and
\[
         \trdeg_{\C(w)}\C(w,f_1,\ldots,f_s)
                              =s-\operatorname{rank}\Lambda .
\]
In every finite relation $\sum_u a_u f^u=0$ with $a_u\in\KK$,
the terms in each coset of $\Lambda$ sum to zero.
\end{theorem}

\begin{proof}
The shift permutes the finitely many roots in the meromorphic
function field of any nonzero polynomial over $\C(w)$. Thus
every member of $\KK$ has an integer period. Conversely, let
$q=f^u=h/g$ be periodic under $T^m$, where $g,h$ are products
of the original functions. All poles of $q$ lie over zeros of
the nonzero entire function
\[
                          D(z)=\prod_{p(y)=z}g(y).
\]
This function has exponential type. Each distinct $w$-value
of a pole contributes an entire progression of step $2\pi\ii m$
to the zeros of $D$. The Jensen count of Lemma~\ref{ends}
shows that there are only finitely many such values. Pole orders
are bounded since each value has finitely many lifts modulo
$\tau^m$. Multiply $q$ by a nonzero polynomial in $w$ to
obtain a holomorphic periodic function $q_0=h_0/g$.

The coefficients of the monic polynomial
$\prod_{p(y)=z}(t-q_0(y))$ are entire and $2\pi\ii m$-periodic.
After multiplication by $D$ they are of exponential type by
expanding $\prod_{p(y)=z}(tg(y)-h_0(y))$. Each coefficient
is itself of exponential type. Indeed for an entire quotient
$A/D$ of this kind, Jensen's formula on circles centered at a
point where $D\ne0$ bounds the mean of $\log^-|D|$ by
$O(1+R)$, using the same bound for $\log^+|D|$.
The mean of $\log^+|A/D|$ has this bound as well. The Poisson
estimate in the concentric half-radius disk gives the assertion.
Periodicity now makes each coefficient a Laurent polynomial in
$e^{z/m}$, since on one period strip exponential type gives
only poles or removable singularities at both ends of $\C^*$.
It follows that $q\in\KK$.

In particular $\Lambda$ is saturated, since a function whose
positive power is algebraic is algebraic. Choose an integral
basis $u_1,\ldots,u_s$ of $\Z^s$ whose first $r$ vectors
form a basis of $\Lambda$. We show that $f^{u_{r+1}},\ldots,
f^{u_s}$ are algebraically independent over $\C(w)$. Clear
denominators in a putative relation and expand the polynomial
coefficients in $w$. After collecting terms and multiplying by
one monomial, there is a minimal linear dependence over $\C$
among terms $w^j f^v$ with nonnegative exponents. All these
terms belong to $\HH$. Two of them must have different $v$,
since $w$ is nonconstant. By Theorem~\ref{borel} their ratio is
periodic, so the nonzero difference of their exponents belongs
both to $\Lambda$ and to the span over $\Z$ of the last $s-r$
basis vectors. This is impossible.

Independence persists over the algebraic extension $\KK$.
Expressing all monomials in the chosen basis now proves the
rank formula and the assertion about cosets, by grouping
according to the last $s-r$ exponents.
\end{proof}

\section{The translates of one function}

\begin{proof}[Proof of Theorem~\ref{main}]
Suppose that some finite family of distinct indexed translates
is algebraically dependent. Applying Theorem~\ref{rank} and
shifting the indices gives integers $a_0,\ldots,a_l$ with
$a_0a_l\ne0$ such that $\prod_{j=0}^l(T^jf)^{a_j}$ is fixed
by $T^m$ for some $m\ge1$. At any $y\in Y$ put
\[
 d_n=\ord_{\tau^ny} f,\quad (Ed)_n=d_{n+1},\qquad
 P(X)=(X^m-1)\sum_{j=0}^l a_jX^j.
\]
Taking orders gives $P(E)d=0$. The integer sequence $d$ is
bounded for each $y$. Otherwise some translates of $f$ would
have arbitrarily high order at $y$ and a subsequence converging
locally to a nonzero holomorphic function, which is impossible.

There are only finitely many states of $\deg P$ consecutive
terms for this sequence. The recurrence determines the next
and the preceding state, so the sequence is periodic. In its
finite Fourier expansion each frequency is a root of unity
annihilated by $P$. The least common multiple $b$ of the orders
of all roots of unity of $P$ thus works for every $y$.
The divisor of $f$ is invariant under $\tau^b$. Counting zeros
of the fiberwise product $\prod_{p(y)=z}f(y)$ as in
Lemma~\ref{ends} gives finiteness of $\pr(f)$.

Conversely, if $\pr(f)$ is finite, first pass to the cover of
Lemma~\ref{ends} for $f$ and choose $S=T^a$ fixing all end
sheets. The set $w^{-1}(\pr(f))$ consists of finitely many
orbits under $\tau^a$. Choose a small closed coordinate disk
about one representative of each orbit, containing no other
allowed point. On their boundary circles the moduli of all
$S^nf$ have a common positive lower bound. Otherwise a nonzero
limit of translates would have a boundary zero, contradicting
Rouch\'e's theorem and the absence of allowed points nearby.

Take two distinct powers of $S$ giving translates closer than
this bound on the entire vertical strip containing the disks.
Applying any common power of $S$ preserves the distance on that
strip. Rouch\'e's theorem on the disks therefore makes the two
divisors identical on every orbit. If the zero set is empty,
this holds for any two powers. Thus for some $k>0$ the quotient
$S^kf/f$ is holomorphic. The two functions have equal slopes
sheet by sheet, so Lemma~\ref{divide} makes the quotient a
constant $\eta$. Its modulus is one by equality of the $Y_0$
norms. Pulling back yields the desired identity on $Y$.
\end{proof}

\section{Hyperplane tests and compatible roots}\label{sec:tests}

Let $F=(1,F_1,\ldots,F_d)$, where the components are
holomorphic and satisfy the growth and compactness conditions
in Section~1. Let $L_j$, $1\le j\le N$, be homogeneous linear
forms defining affine hyperplanes $L_j(1,x)=0$. A test requires
$\pr(L_j(F))$ to be locally finite in $\C^*$, so it excludes
$L_j(F)\equiv0$. Put $L_0(x)=x_0$.

\begin{theorem}\label{test}
These tests force $T^m F=F$ for some $m\ge1$ for every such
$F$ if and only if each affine line contained in none of the
hyperplanes meets their union in at least two distinct points.
\end{theorem}

After adding the hyperplane at infinity, the line condition is
the classical condition that every projective line meets the
union in at least three points. See Zaidenberg \cite[\S3]{Zai}
for the geometry of hyperplane complements. Here the curve can
meet each hyperplane above infinitely many distinct base values.

\begin{proof}
Failure of the line condition is equivalent to the existence of
$u,v\in\C^{d+1}$ with
\begin{equation}\label{bad}
 u_0=1,\quad v_0=0,\quad v\ne0,\qquad
 \text{exactly one of }L_j(u),L_j(v)\text{ is zero for each }j.
\end{equation}
Use the unique intersection, if present, as the origin of the
line. Conversely $u+\lambda v$ has at most one intersection.
In this case $F=u+e^{\sqrt2\,p}v$ passes every test without a
single hit and has no integer period.

For sufficiency write $A=(L_0,\ldots,L_N)$ as a linear map.
A nonzero kernel vector gives $v$ in \eqref{bad} with $u$ a
generic affine point. Thus we may assume $A$ injective.
Partition the functions $g_j=L_j(F)$, including $g_0=1$,
by the equivalence relation that $g_i/g_j$ has an integer
period. By Theorem~\ref{borel} every minimal linear dependence
is contained in one class. All linear relations therefore
split over the classes, since subtraction of a suitable
multiple of a minimal relation reduces the support.

At a point where all $g_j$ are nonzero, split $A(F)$ into
the coordinates in the class of $1$ and the remaining coordinates,
putting zeros elsewhere. Both vectors belong to the image of
$A$, since every linear form annihilating that image annihilates
each part. If the second part is nonzero, their inverse images
give $u,v$ in \eqref{bad}. Otherwise all $g_j$ have integer
periods. Taking a common multiple and using injectivity gives
the conclusion.
\end{proof}

\begin{corollary}\label{targets}
For a monic equation
\[
                 B(t)=t^d+F_1t^{d-1}+\cdots+F_d
\]
it suffices to test $B(a)$ at any $2d$ distinct complex numbers
$a$. Any prescribed $2d-1$ numbers can fail. On the plane the
conclusion makes each coefficient a Laurent polynomial in
$e^{z/m}$ for one common $m$.
\end{corollary}
\begin{proof}
In \eqref{bad}, $u$ represents a monic polynomial $U$ of
degree $d$ and $v$ a nonzero polynomial $V$ of degree at most
$d-1$. Each tested value must be a root of exactly one of them.
There are at most $2d-1$ such values, and any prescribed set
of this size can be split into sets of $d$ and $d-1$ roots.
The Laurent assertion follows from periodicity and the growth
bound as in Theorem~\ref{rank}.
\end{proof}

\subsection*{Finite and locally finite sets of hits}
Let $\mathcal W$ be the space of sequences
$\ww=(w_n)_{n\ge1}$ in $\C^*$ with $w_k=w_n^{n/k}$ whenever
$k\mid n$, with the product topology. Write $w=w_1$. We allow
an additional coordinate $y$ satisfying
\[
                    y^2=D(w)
\]
for a nonconstant square-free polynomial $D$ with $D(0)\ne0$.
In all statements below one may omit $y$.
A function is of finite level if it depends only on $w_m$ and
$y$ for some $m$. Consider continuous functions holomorphic on
the logarithmic leaves and bounded by
$A\exp(B|\log |w||)$. A leaf is obtained by putting
$w_n=\xi_n e^{z/n}$ for a compatible choice of roots of unity
$\xi_n^n=1$, on the surface $y^2=D(e^z)$. Holomorphy includes
the branch points in their surface coordinates.

Each test now counts the base values $w$ of all hits on this
space. Prescribe a subset $I$ of the tests to have \emph{finite}
hit sets in $\C^*$, and require local finiteness for the others.

\begin{theorem}\label{mixed}
The mixed tests force finite level for every $F$ if and only if
there is no pair in \eqref{bad} with $L_j(v)=0$ for all $j\in I$.
Consequently the following bounds are sharp.
\begin{enumerate}
\item For $N$ distinct evaluations of a monic polynomial of
degree $d$, with $s$ finite tests, the criterion is
\[
                           s\ge d\quad\text{or}\quad N\ge2d.
\]
\item If the affine hyperplanes for the finite tests are fixed
and their linear parts have rank $r$, the least number of
additional locally finite tests, with free choice of their
hyperplanes, is $2(d-r)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Restrict to the leaf $\xi_n=1$ with $p=z$ and
$\tau(z,y)=(z+2\pi\ii,y)$. The surface is connected, since a
simple zero of $D(e^z)$ exchanges the two sheets.
The group of compatible choices $(\xi_n)$ is compact and is
the closure of the integer shifts $(e^{2\pi\ii j/n})_n$,
by taking common multiples of finite lists of indices.
Thus this leaf is dense. On $|w|=1$ the entire space is
compact. Uniform continuity under the group action gives
the required compactness of translates on $Y_0$.
An integer period $m$ on the leaf gives level $m$ on the full
space by continuity, since shifts by multiples of $m$ are dense
in the subgroup $\xi_m=1$. The converse is immediate.

For a finite test the scalar $g=L_j(F)$ satisfies
$T^mg=\eta g$ by Theorem~\ref{main}. Here $\eta$ is a root of
unity. At a point where $g\ne0$, continuity in the compact
group gives an integer $h\ge1$ such that
$|\eta^{hk}-1|<1$ for all integers $k$, by taking $h$ divisible by the finitely many indices
specifying an identity neighborhood in the group. The averages of the powers of $\eta^h$ would tend
to zero if $\eta^h\ne1$. Thus each finite test belongs to the
class of $1$ in the proof of Theorem~\ref{test}. That proof
now yields the strengthened obstruction whenever finite level
fails.

Conversely, given such a pair, set
\[
                  F=u+v\prod_{k\ge1}(1+2^{-k}w_{m_k}),
                \qquad m_k=(k+1)! .
\]
Uniform convergence on compact annuli gives continuity and
leafwise holomorphy. The bound following \eqref{example} applies
on all leaves. Finite tests are nonzero constants and the other
tests have locally finite hit sets. On the distinguished leaf
the product has infinitely many projected zeros, so its shifts
are algebraically independent by Theorem~\ref{main}. In
particular $F$ has no finite level.

For evaluations all $s$ finite targets must be roots of $V$
in the proof of Corollary~\ref{targets}. If $s<d$ and $N<2d$,
assign $\max(s,N-d)$ targets to $V$, including the finite ones.
Assign the rest to $U$, filling its degree with untested roots.
This proves the first criterion.

For the second, let $W$ be the common kernel of the linear
parts of the finite tests, of dimension $k=d-r$. If $k=0$ the
criterion is immediate. Otherwise restrict the other tests to
a generic affine translate of $W$. Constant restrictions are
nonzero and can be discarded. With fewer than $2k$ remaining
tests, add the hyperplane at infinity and complete the list to
$2k$ projective hyperplanes in $\PP^k$. By Snurnitsyn's line
theorem \cite{Sn}, some projective line meets their union in
at most two points. Its affine part gives \eqref{bad} with
direction in $W$. For the upper bound choose $k$ linear
coordinates restricting to an isomorphism on $W$ and use
them as the coefficients of a monic polynomial of degree $k$.
Testing at $2k$ distinct points excludes every nonzero
direction in $W$ by Corollary~\ref{targets}.
\end{proof}

\begin{corollary}\label{tower}
Let $g$ be a nonzero scalar function on the compatible roots,
with or without the double cover, satisfying the stated growth,
continuity and leafwise holomorphy conditions. Suppose its
projected zeros are locally finite. Then $g$ has finite level
if and only if its restriction to the distinguished leaf
satisfies a nonzero polynomial difference equation over $\C(w)$.
Otherwise its integer translates on that leaf are algebraically
independent, even over $\KK$.
\end{corollary}

\begin{proof}
The restriction is nonzero by density. A difference equation
puts it in the first case of Theorem~\ref{main}, and the
compact group argument above removes the multiplier by a
further iterate. A function at level $m$ satisfies $T^mg=g$.
The assertion over $\KK$ follows by algebraicity.
\end{proof}

For example, with $d=2$ one finite test on the first coordinate
and two locally finite tests on the second suffice. No three
evaluations of the same monic quadratic with just one finite
test suffice. The distinction persists on the double cover.
In the counterexample one may multiply the product by $a+y$.
This adds only finitely many projected zeros and leaves
the finite tests constant. The two values of $F$ over the same
root sequence then differ whenever $y\ne0$ and the product
is nonzero. Even without the extra multiplier, one can prescribe
any infinite subset of $\Z$ in which the product must place
all its projected zeros. Choose distinct $s_k$ in that subset
with $|s_k|\ge 2^{km_k}$, take $c_k^{m_k}=s_k$ and use factors
$1-w_{m_k}/c_k$. The same estimates apply. Thus infinitely
many allowed integer positions can support the full independence
conclusion of Corollary~\ref{tower}.

\subsection*{Limits of the hypotheses}
Uniform compactness on the full vertical line is essential.
The entire function $\sinh z/z$ with its removable value at
zero tends uniformly to zero at imaginary infinity on every
closed vertical strip. Every nonzero level therefore has only
finitely many hits in such a strip. The zero level projects
into $\{1,-1\}$. Yet the function has no integer period,
and its shifts have no uniformly convergent subsequence on
the imaginary axis as the indices tend to infinity.

Writing $f(z)=\sinh(z)/z$, one has $(T-1)^2(1/f)=0$,
so these shifts are dependent without any scalar shift law.
Local finiteness cannot be dropped either. The function
$1+e^{\sqrt2 z}$ has projected zeros dense on the unit circle.
Its shifts span a two-dimensional space and no positive shift
acts on it by scalar multiplication.

The growth assumption is essential even on $\mathcal W$.
For any nonempty finite set $A\subset\C$, start with a
constant $f_0\notin A$ and $m_0=1$. With $m_n=(n+1)!$ set
\[
        f_{n+1}=f_n+\epsilon_n w_{m_{n+1}}
                             \prod_{a\in A}(f_n-a).
\]
Choose $\epsilon_n\ne0$ so small that
\[
 |f_{n+1}-f_n|\le 2^{-n-2}\min\bigl(1,\min_{a\in A}|f_n-a|\bigr)
                         \qquad (|w|\le n+1).
\]
This is possible by
bounding each product with one factor omitted, since every
$f_n$ is a polynomial in $w_{m_n}$. The limit is continuous
and holomorphic on leaves. On each fixed disk the sets of
hits eventually stay fixed, even in the limit, because the
relative errors are summable and less than one. Each $f_n$ for $n\ge1$ is nonconstant, so the projected
hits there are finite.
Indeed the frequencies of an increment on the unit circle of
compatible roots lie in
$1/m_{n+1}+\Z_{\ge0}/m_n$. These sets are pairwise disjoint
and avoid zero. Indeed, the new set misses $m_n^{-1}\Z$,
which contains every earlier set. By induction $f_n$, as a
polynomial in $w_{m_n}$, has constant term $f_0$. Hence the
coefficient of the lowest frequency $1/m_{n+1}$ in the increment
is exactly $\epsilon_n\prod_{a\in A}(f_0-a)\ne0$. This frequency
has reduced denominator $m_{n+1}$, although higher frequencies
in the same increment may reduce. Orthogonality of characters
and uniform convergence on the compact group of compatible roots
of unit modulus show that this coefficient survives in the limit.
A function at level $m$ has frequencies only in $m^{-1}\Z$, since
it factors through $w_m$. No fixed $m$ is divisible by all the
$m_{n+1}$. Thus the limit has no finite
level. Taking $A$ to contain two points gives a counterexample
to the scalar periodicity test without the growth bound.

\subsection*{From root coordinates to sheets}
The preceding tests control dependence on the root coordinates.
After descent a polynomial can still vary among the sheets of the
cover. We now describe the filtration that measures this remaining
dependence. In Sections~\ref{s:cost}--\ref{s:poles} the polynomial
avoids a lattice off a deleted set. Its growth is a consequence
of the bounds on that set. This step is essential in view of the
preceding counterexample. We use $f$ for the covering map from
now on and $p$ for a finite root coordinate.

\section{The filtration of a cover}\label{s:intro}
Let $f:X\to\PP^1$ be a finite map of degree $n\ge2$ from a smooth
connected complex projective curve. Write $w$ for the base
coordinate, $F=\C(w)$ and
\[
 E=f_*\OO_X=\bigoplus_{j=0}^{n-1}\OO(-a_j),
 \qquad 0=a_0<a_1\le\cdots\le a_{n-1}.
\]
Here we use the splitting theorem on $\PP^1$ and $H^0(X,\OO_X)=\C$.
Choose the unit as the first basis vector. Write $e_j$ for the
affine basis on $\mathbb A^1_w$ given by the splitting, so that
$e_j$ is a function on $X$ with poles bounded by $a_jf^*(\infty)$.
For integers $b\ge0$, put
\begin{equation}\label{eq:fil}
 E_{\le b}=\operatorname{im}\big(H^0(E(b))\otimes\OO(-b)\to E\big),
 \qquad K_b=F(e_j:a_j\le b).
\end{equation}
The image is the sum of the terms with $a_j\le b$. Its generic
fiber generates $K_b$, so both objects are intrinsic. Two points over
a finite base value agree on every function with pole bound
$bf^*(\infty)$ exactly when they agree on every $e_j$ with
$a_j\le b$. This equivalence partitions the fiber.
Generically there are $[K_b:F]$ classes. Indeed, two embeddings of
$\C(X)$ into a normal closure agree on these functions precisely
when they agree on $K_b$. Distinct conjugate functions coincide
at only finitely many points of the normal curve.

The splitting alone can leave much freedom in this partition.
For example, with $a_j=aj$ and $n=4$, cyclic covers with the same
$a$ can have either two or four classes at $b=a$. We describe all
such jumps and the loci where they occur.

\subsection{Arithmetic splitting}
Fix $a\ge1$, set $L=\OO(a)$ and suppose for now that
\[
 E=\bigoplus_{j=0}^{n-1}L^{-j},\qquad
 E_{<r}=\bigoplus_{0\le j<r}L^{-j}\quad(1\le r\le n).
\]
Call $r$ a \emph{subalgebra rank} if $E_{<r}$ is closed under
multiplication. This records only intermediate covers detected by
the initial segments of the splitting.

\begin{theorem}\label{t:fil}
The subalgebra ranks form a strict divisibility chain
\begin{equation}\label{eq:chain}
  1=D_0\mid D_1\mid\cdots\mid D_k=n,\qquad
  d_i=D_i/D_{i-1}>1.
\end{equation}
Each $E_{<D_i}$ is the direct image of the structure sheaf of a
smooth intermediate cover of degree $D_i$. For $D_{i-1}\le j<D_i$
the algebra generated by $E_{<j+1}$ is $E_{<D_i}$ and
$[K_{aj}:F]=D_i$. In particular, the least pole bound separating a
general fiber is $aD_{k-1}$. Every chain \eqref{eq:chain} occurs
for a cyclic cover unramified over $0$ and $\infty$.
\end{theorem}

Let $\UU$ be the space of commutative associative algebra laws
$E\otimes E\to E$ with fixed unit $e_0$ whose relative spectrum is
smooth. We keep the identification with $E$. This is an open
condition in the affine scheme of laws, by flatness and properness
of the universal curve. Connectedness follows from $H^0(E)=\C$.
For $1<r<n$ let $Z_r$ be the closed locus of subalgebra rank $r$.
Let $\Delta$ be the determinant of the bundle endomorphism whose
columns are $1,e_1,e_1^2,\ldots,e_1^{n-1}$, interpreting each
power as a map $L^{-j}\to E$. It is scalar on $\PP^1$.

\begin{theorem}\label{t:geometry}
The space $\UU$ is smooth and irreducible. The reduced complement
of the locus where $E_{<2}$ generates $E$ is a simple normal
crossings divisor. Its irreducible components are $Z_r$ for
$1<r<n$ dividing $n$, and
\begin{equation}\label{eq:det}
 \operatorname{div}(\Delta)
   =\sum_{\substack{r\mid n\\1<r<n}}
        \frac{n}{2}\left(\frac nr-1\right) Z_r .
\end{equation}
An intersection of distinct components is nonempty exactly when
their indices form a divisibility chain. Each nonempty intersection
is smooth and irreducible of codimension the number of indices.
Thus the dual complex is the order complex of the proper nontrivial
divisors of $n$. All conclusions persist on requiring the cover to
be unramified over $0$ and $\infty$.
\end{theorem}

For prime degree the divisor is empty. At degree $12$ the
components have indices $2,3,4,6$, and the nonempty pairwise
intersections have indices $(2,4),(2,6),(3,6)$. The distinction
between the reduced divisor and \eqref{eq:det} is already visible
in degree four.

\subsection{Context and analytic interpretation}
Vemulapalli \cite[\S7]{V} studies flags, field towers and
multiplication constraints in the theory of scrollar invariants.
Vakil and Vemulapalli \cite[Fig.~3 and Lemma 3.20]{VV} discuss
monogenic covers and numerical constraints forcing subalgebras.
Frengley and Vemulapalli \cite{FV} study realizability of
splittings for sextic covers. Iterated monic equations and their
deformations by terms linear in the next variable occur in the
work of Catanese and Lee \cite{CL}. Here the splitting is fixed.
We use such equations as an exhaustive system of coordinates for
algebra laws, identify the independent equations for intermediate
covers, and compute the entire power determinant divisor.

Section~\ref{s:cost} returns to arbitrary splittings. Suppose the
base carries every compatible choice of roots of $w$. A test gives
an unordered list of $\ell$ complex numbers, varies holomorphically
along logarithmic leaves and avoids a prescribed lattice. We allow
a locally finite exceptional set in the base. Theorem~\ref{t:cost}
identifies the partition obtained under two growth bounds on this
set with the partition in \eqref{eq:fil}. For arithmetic splitting,
each jump therefore has both a geometric locus and an exact analytic
cost.

\section{The intermediate algebras and their coordinates}
\subsection{A basis adapted to the ranks}
On the generic fiber write $W_j=\langle e_0,\ldots,e_j\rangle_F$,
setting $W_j=\C(X)$ for $j\ge n-1$. Absence of maps
$L^{-h}\to L^{-t}$ for $t>h$ gives
\[
 W_rW_s\subset W_{r+s}.
\]
Begin with the field $W_0=F$ of degree $D_0=1$. Whenever
$W_{D_{i-1}-1}$ is a field and $D_{i-1}<n$, adjoin
$x_i=e_{D_{i-1}}$ to this field. Denote the relative degree by
$d_i$ and the degree over $F$ by $D_i$. Since $x_i$ lies outside
the preceding field, $d_i>1$.

For $0\le h<D_i$ use the unique digits
\begin{equation}\label{eq:radix}
 h=\sum_{\nu=1}^i c_\nu D_{\nu-1},\quad
 0\le c_\nu<d_\nu,\qquad
 M_h=\prod_{\nu=1}^i x_\nu^{c_\nu}.
\end{equation}
The power basis at each extension shows that these products form
a basis of the new field. As $M_h\in W_h$, triangularity gives
$\langle M_0,\ldots,M_h\rangle_F=W_h$. In particular the new
field equals $W_{D_i-1}$. Iteration ends at degree $n$.

Each $M_h$ is a global map $L^{-h}\to E$, with nonzero constant
diagonal entry in $L^{-h}$ by generic independence. Consequently
the products give a basis in the split-bundle sense everywhere,
including the branch fibers. Each $E_{<D_i}$ is closed under
multiplication since its generic fiber is a field and the quotient
is locally free. It is the integral closure of $\OO$ in its own
generic field. Indeed $E$ is the integral closure in $\C(X)$, and its
intersection with the smaller field equals $E_{<D_i}$ by the
direct summand property. This proves the smoothness assertion.
If $D_{i-1}\le j<D_i$, the indicated initial part contains all of
$x_1,\ldots,x_i$, and their products span $E_{<D_i}$. This gives
the generation assertion of Theorem~\ref{t:fil} and excludes
further ranks.

\subsection{Realization with cyclic monodromy}\label{s:cyc}
For a prescribed chain \eqref{eq:chain} put $D_{-1}=0$. Choose
squarefree pairwise coprime polynomials $A_i$ with nonzero roots
and degrees $a(D_i-D_{i-2})$. Take the smooth projective
normalization of
\begin{equation}\label{eq:cyc}
 y^n=\prod_{i=1}^k A_i(w)^{D_{i-1}}.
\end{equation}
A root of $A_1$ gives an Eisenstein place. The extension is cyclic
of degree $n$. The identity
\begin{equation}\label{eq:tele}
 \sum_{h=1}^i D_{h-1}(D_h-D_{h-2})=D_iD_{i-1}
\end{equation}
shows that the degree on the right of \eqref{eq:cyc} is
$anD_{k-1}$. Both endpoints are unramified.

For $0\le u<n$, the affine eigenline of character $u$ is generated by
\[
 B_u=y^u\prod_{h=1}^k A_h^{-\lfloor uD_{h-1}/n\rfloor}.
\]
In fact the valuation of $B_u$ above a zero of $A_h$, divided by
the ramification index, is the fractional part
$\{uD_{h-1}/n\}$, and it is zero at all other finite places.
An eigenfunction is a rational multiple of $B_u$ over $F$.
It is regular over the affine line exactly when that multiple is
polynomial. The character projections preserve regularity.
At every point over infinity the pole order of $B_u$ is
\[
 \sum_{h=1}^k a(D_h-D_{h-2})\{uD_{h-1}/n\}.
\]
Write the character in the opposite digit order,
$u=\sum_{i=1}^k c_i n/D_i$ with $0\le c_i<d_i$. Then
\[
 \{uD_{h-1}/n\}=\sum_{i=h}^k c_i D_{h-1}/D_i .
\]
The right side is at most $1-D_{h-1}/n$ by telescoping.
Interchanging sums and using \eqref{eq:tele} gives pole order
$a\sum_i c_iD_{i-1}$. The eigenlines therefore give the required
splitting. The characters of weights less than $D_i$ are precisely
the multiples of $n/D_i$, with weight defined by dividing pole
order by $a$. They generate the field $F(y^{n/D_i})$.
The character $n/D_i$ already occurs at weight $D_{i-1}$.
This proves the exact rank assertion and finishes
Theorem~\ref{t:fil}.

\begin{example}\label{ex:four}
Take two quartic covers as in \eqref{eq:cyc},
\[
 y^4=A,\quad \deg A=4a,\qquad
 y^4=BC^2,\quad \deg B=2a,\quad \deg C=3a.
\]
Both have group $\Z/4\Z$ and splitting degrees $0,-a,-2a,-3a$.
In the first case $y$ has pole bound $a$ and generates.
In the second the first nonconstant function is $y^2/C$, whose
square is $B$. Its field has degree two and the full field first
appears at $2a$. Thus an inference of generation at the first
step from the arithmetic vertex in the primitive setting of
\cite[Fig.~3]{VV} needs care for imprimitive covers. Even a cyclic
quartic with an intermediate quadratic field need not detect that
field at its first step, as the first equation shows.
\end{example}

\subsection{Charts of the space of laws}
Fix a chain \eqref{eq:chain}. On the open subset where the maps
$M_h$ in \eqref{eq:radix} give a basis, use $x_i=e_{D_{i-1}}$
as before. We allow the chain used to specify the chart to be a
refinement of the actual chain. The equations in this basis are
\begin{equation}\label{eq:chart}
 x_i^{d_i}=\sum_{h=0}^{D_i-1} b_{ih}M_h+\lambda_i x_{i+1},
 \qquad b_{ih}\in H^0(L^{D_i-h}),\quad\lambda_i\in\C,
\end{equation}
with the last term omitted for $i=k$. These are all possible
terms by weight and $M_{D_i}=x_{i+1}$ for $i<k$.

Conversely, form the quotient of the symmetric algebra of
$\bigoplus_i L^{-D_{i-1}}$ by these equations. In a local frame,
order monomials by weight and break ties lexicographically with
$x_1>\cdots>x_k$. The leading monomials $x_i^{d_i}$ are monic and
pairwise coprime. Reduction ends because the order decreases.
For a product containing two different reducible powers, reductions
in either order can be continued to the product with both powers
replaced by their right sides. Induction on the monomial order
therefore gives a unique normal form, over any coefficient ring.
The standard monomials $M_h$ give a free basis, and their weights
give the stated splitting on changing frames.

A second coordinate is the triangular bundle automorphism taking
$e_h$ to $M_h$. Its columns of indices $0,D_0,\ldots,D_{k-1}$
are fixed. All remaining entries above the diagonal are arbitrary
sections of the indicated Hom bundles, and the remaining diagonal
entries are arbitrary nonzero constants. Transporting the quotient
algebra by this automorphism recovers the original law. Conversely
every such choice gives the specified columns of products. The
maps in both directions are regular, since extracting coefficients
uses only inversion of the triangular basis matrix. Thus the chart
is an open subset of affine space, with smoothness of the curve
and any endpoint restrictions imposed as open conditions.
Section~\ref{s:cyc} supplies a point even with those restrictions.
The basis construction above shows that the charts cover $\UU$.

If $D_{i-1}<r<D_i$, closure of $E_{<r}$ would include the products
of the first $i$ generators and hence all $D_i$ basis monomials.
For $r=D_i<n$, closure holds exactly on $\lambda_i=0$. Necessity
uses $x_i^{d_i}$, and sufficiency follows by reducing products in
the first $i$ variables. In particular the closure equations cut
out that coordinate hyperplane scheme-theoretically.

In reducing $x_1^j$, $0\le j<n$, the only terms that preserve
weight use the adjacent terms $\lambda_i x_{i+1}$. Successive
division of $j$ by the radices therefore gives coefficient
$\prod_{i<k}\lambda_i^{\lfloor j/D_i\rfloor}$ on $M_j$. The
determinant in the original basis differs by a unit from the
product of these coefficients. Summing the exponents gives
\[
 \sum_{j=0}^{n-1}\lfloor j/D_i\rfloor
    = D_i\binom{n/D_i}{2}.
\]
This proves \eqref{eq:det} locally. With all $\lambda_i$ nonzero
the powers form a basis. If any vanishes, a proper initial
subalgebra contains $E_{<2}$.

Finally, the stratum with exactly a prescribed chain lies entirely
in the chart for that chain. It is the nonempty open subset of a
coordinate subspace given there by vanishing of all $\lambda_i$.
It is irreducible. At a point with a refined chain, work in the
chart for that refinement. Keeping only the prescribed coordinates
zero and varying the others to nonzero values shows that the exact
stratum is dense in the corresponding intersection. This applies
also to the empty set of proper ranks. The coordinate descriptions
give smoothness, codimension and simple normal crossings, completing
Theorem~\ref{t:geometry}.

\section{The cost of separating sheets}\label{s:cost}
We now allow arbitrary splitting degrees $a_j$ as in
\eqref{eq:fil}. Assume $f$ is unramified over $0$ and $\infty$.
Use the product topology restricted to the inverse limit
\[
 \mathcal T_f=\{(x,\ww):x\in X,\ w_m\in\C^*,\
      f(x)=w_1=w,\ w_j=w_m^{m/j}\text{ for }j\mid m\}.
\]
For $\xi\in\Zh=\varprojlim_m\Z/m\Z$ a logarithmic parametrization is
\begin{equation}\label{eq:leaf}
 f(x)=e^z,\qquad w_m=\exp((z+2\pi\ii\xi_m)/m).
\end{equation}
Holomorphy on a leaf means holomorphy on the Riemann surface
of pairs $(x,z)$ in \eqref{eq:leaf}, including ramification points.

Fix any $A\subset\Z\setminus\{0\}$, whose points are removed
at no cost. An additional set $S\subset\C^*\setminus A$ must be
locally finite in $\C^*$. Delete all states over $A\cup S$. For
$T>1$ put
\[
 N_+(T)=\#\{w\in S:1\le |w|\le T\},\qquad
 N_-(T)=\#\{w\in S:T^{-1}\le |w|<1\}.
\]
Given finite $\delta_\pm\ge0$, the bounds on the extra deletions are
\begin{equation}\label{eq:bounds}
 \limsup_{T\to\infty}\frac{\log(1+N_\pm(T))}{\log T}\le\delta_\pm .
\end{equation}
Take $\Lambda=\Z$ or $\Z[\ii]$, with $s=1$ or $2$, respectively.
A test is a monic polynomial $B(t)$ of fixed degree $\ell\ge1$
with continuous, leafwise holomorphic coefficients on the retained
states, all of whose roots avoid $\Lambda$. Repetition is allowed.
At fixed $\ww$, a pair of points over $w\notin A$ can be separated
if some admissible $S$ retaining $w$ and some test give different
polynomials there.

\begin{theorem}\label{t:cost}
Set $u_\pm=\ell\delta_\pm/s$. Let $b$ be the greatest nonnegative
integer satisfying
\begin{equation}\label{eq:budget}
 b<u_++u_- \quad\text{or}\quad
 b=u_++u_-\ \text{ and }\ u_-\in\mathbb Q.
\end{equation}
Two points at fixed $\ww$ can be separated if and only if some
$e_j$ with $a_j\le b$ differs on them. One choice of $S$ and one
test realize the resulting partition over every retained base value
outside a finite set, and over any prescribed finite list of values
outside $A$. The extra deletions can avoid any prescribed compact
annulus in $\C^*$. The generic number of classes is $[K_b:F]$.
\end{theorem}

This is an existence assertion with freedom to locate the extra
deletions. It makes no sufficiency assertion for a specified $S$.
The upper bound applies to each such $S$.

For example, let $\ell=s=1$ and $\delta_-+\delta_+=1$.
The allocation $(\delta_-,\delta_+)=(1/2,1/2)$ gives $b=1$,
attainable at root level $m=2$. The allocation
$(1/\sqrt{2},1-1/\sqrt{2})$ gives $b=0$. Each one-sided
allocation of this unit budget gives $b=1$. At total budget
zero the only possible allocation gives $b=0$.

\begin{corollary}\label{c:cost}
With arithmetic splitting and chain \eqref{eq:chain}, the least
sum $\delta_++\delta_-$ giving full generic separation is
$saD_{k-1}/\ell$. At this sum precisely the rational allocations
$u_-\in[0,aD_{k-1}]\cap\mathbb Q$ work. For each $i\ge1$ the
corresponding least sum for at least $D_i$ classes is
$saD_{i-1}/\ell$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{t:fil} to \eqref{eq:budget}. Taking $u_-=0$
attains every stated minimum.
\end{proof}

For a double cover $v^2=D(w)$ with $D$ squarefree of degree $2a$
and $D(0)\ne0$, the two basis functions are $1,v$, so the cost is
$sa/\ell$. In Example~\ref{ex:four} it is $sa/\ell$ for the first
quartic and $2sa/\ell$ for the second. More generally, if $p_0$
is the smallest prime divisor of $n$, the maximum and minimum costs
at fixed arithmetic splitting have ratio $n/p_0$, even among cyclic
covers. Indeed the largest possible penultimate rank is $n/p_0$,
and both extremes occur by \eqref{eq:cyc}.

\section{Finite descent on the inverse limit}\label{s:descent}
We first show that a test uses only finitely many root coordinates.
This step uses finiteness of the two growth exponents. The sharper
estimates in Section~\ref{s:poles} will count only the additional
deletions.

\subsection{Growth and integer values}
We give the analytic argument for unordered roots to allow
collisions and constant factors.
\begin{lemma}\label{l:hit}
Let $G(z,t)=t^d+\sum_{j=1}^d g_j(z)t^{d-j}$ have holomorphic
coefficients on a right half-plane, bounded on each closed vertical
strip therein. Define
\[
 \Phi(x)=\log\max\big(1,\max_j\sup_{\re z=x}|g_j(z)|^{1/j}\big).
\]
If the limiting right slope of $\Phi$ is positive, possibly infinite,
there are $z_\nu$ with $x_\nu=\re z_\nu\to\infty$ and constants
$c,C>0$ such that at least $c\exp(\Phi(x_\nu))$ distinct integers
occur as roots for $|z-z_\nu|\le C$.
\end{lemma}
\begin{proof}
The three-lines theorem gives convexity. For each large integer
$\nu$, we can choose $a_\nu\ge\nu$ with
$m_\nu=\Phi'_+(a_\nu)$ bounded below by a fixed positive constant
and
\[
 \Phi'_+(a_\nu+4\nu/m_\nu)\le (1+1/\nu)m_\nu .
\]
Otherwise repeated steps $4\nu/\Phi'_+(x)$, for that fixed $\nu$,
would force the derivative to become unbounded in a finite interval.
Put $x_\nu=a_\nu+2\nu/m_\nu$, $M_\nu=\exp(\Phi(x_\nu))$. Uniformly
on bounded real intervals,
\[
 \Phi(x_\nu+u/m_\nu)-\Phi(x_\nu)\longrightarrow u.
\]
Choose $z_\nu$ on the line $x_\nu$ with
$|g_j(z_\nu)|^{1/j}\ge M_\nu/2$ for some $j$, fixed after passage
to a subsequence. The normalized coefficients
$M_\nu^{-j}g_j(z_\nu+v/m_\nu)$ form normal families on expanding
disks. Each entire limit is bounded by $e^{j\re v}$, hence is a
constant times $e^{jv}$ by Liouville's theorem. Consequently
\[
 M_\nu^{-d}G(z_\nu+v/m_\nu,M_\nu t)
        \longrightarrow e^{dv}Q(te^{-v})
\]
locally uniformly along a subsequence, with $Q$ monic and having a
nonzero root. At $t=1$ take a small circle around a zero in $v$
of the limit, with no zero on the circle. Rouch\'e's theorem gives
a zero inside for each $t$ in a fixed disk about $1$ and all large
$\nu$. Multiplying that disk by $M_\nu$ gives the asserted count.
\end{proof}

\subsection{The descent argument}
Let $X_m$ be the pullback of $f$ under $w=p^m$ on the projective
line. It is smooth by the endpoint assumption. The logarithmic
surface in \eqref{eq:leaf} is connected. Indeed the complement of
the zeros and poles in $X$ is connected, and a small loop about
a simple zero maps to a loop of winding number one. This gives
transitive monodromy on all logarithms and also on the $m$-th
roots. In particular $X_m$ is connected.

\begin{proposition}\label{p:finite}
Every test as in Theorem~\ref{t:cost} descends for some $m$ to a
monic polynomial on $X_m$ with meromorphic coefficients regular
away from $p=0,\infty$.
\end{proposition}
\begin{proof}
For a fixed transverse coordinate $\xi$ form the product
\[
 G_\xi(z,t)=\prod_{x:\, f(x)=e^z}B(x,\ww,t),
\]
counting local degrees. The product is holomorphic off the lifted
holes $H_0=\{z:e^z\in A\cup S\}$. At a branch value this follows
by symmetry and local boundedness. We have joint continuity in
$(\xi,z)$ there and
\begin{equation}\label{eq:shift}
 G_{\xi+h}(z,t)=G_\xi(z+2\pi\ii h,t)\qquad(h\in\Z).
\end{equation}

\emph{Filling holes and bounding growth.}
At an isolated hole $z_*$ substitute $z=z_*+e^{-v}$ and apply
Lemma~\ref{l:hit} on a sufficiently far right half-plane. Strip
boundedness follows from periodicity in $\operatorname{Im}v$.
No integer is attained there, so the nonnegative convex function
of that lemma has limiting slope zero and is bounded towards the
right. Hence the coefficients extend. Cauchy's formula on small
circles gives joint continuity of the extensions. The elementary
root bound for $G_\xi$ gives local boundedness of each factor $B$,
so it extends on the surface as well, with joint continuity by
the same argument in a local coordinate.

On each closed vertical strip all $G_\xi$ are uniformly bounded
coefficientwise by \eqref{eq:shift} and compactness. For $\xi=0$
apply Lemma~\ref{l:hit} on both ends, reflecting $z$ for the
negative end. In a disk of any fixed radius centered at real part
$x$, the number of points in $H_0$ is $O(e^{C(1+|x|)})$ by
\eqref{eq:bounds}, including the free integers. Each accounts for
at most $n\ell$ distinct targets. An infinite limiting slope would
give $\Phi(x)/x\to\infty$ in the outgoing coordinate, contradicting
the lemma. The coefficients are thus bounded by $C e^{C|\re z|}$.
Integer translates and density of $\Z$ in $\Zh$ give this same
bound for all $\xi$.

\emph{Applying the finite tests on the cover.}
Write $Y=\{(x,z): f(x)=e^z\}$ and use the projection to $z$.
This is the connected finite proper cover of the plane described
above. Put $\tau(x,z)=(x,z+2\pi\ii)$. Write $B_\xi(x,z,t)$
for the extended polynomial on this surface. Its coefficients
are bounded by $C'e^{C'|\re z|}$, uniformly in $\xi$, by the
root bound for $G_\xi$ and the elementary symmetric functions.
We have
\[
 B_{\xi+h}(x,z,t)=B_\xi(x,z+2\pi\ii h,t),\qquad h\in\Z,
\]
first away from the holes and then everywhere by continuity.

On $Y_0$ the map from $\xi$ to the coefficient tuple of $B_\xi$
is continuous in the uniform norm. Indeed, on the compact part
of $Y_0$ with $0\le\operatorname{Im}z\le2\pi$, joint continuity
gives uniform continuity in $\xi$. Translating any point into
this part changes both parameters by the same integer, preserving
congruence modulo every fixed integer. The estimate therefore
holds on the entire $Y_0$. Compactness of $\Zh$ gives relative
compactness of the translates of $B_0$ there.

Choose $2\ell$ distinct integers $q$. Each $B_0(x,z,q)$ is
nonzero off the lifted holes, since $\Z\subseteq\Lambda$.
Its projected zero set lies in $A\cup S$, locally finite in
$\C^*$. Corollary~\ref{targets}, applied to $B_0$ on $Y$,
now gives $T^m B_0=B_0$ for some $m\ge1$. The degree in this
application is $\ell$. The product of degree $n\ell$ served
only to bound the growth and fill the holes.

The shift identity gives $B_{h+mk}=B_h$ for all integers $h,k$.
By continuity and density this becomes
$B_{\xi+\eta}=B_\xi$ for every $\xi\in\Zh$ and $\eta\in m\Zh$.
In \eqref{eq:leaf}, two parameters above the same $x$ give the
same $w_m$ exactly when, after aligning their logarithms by an
integer shift, the parameters agree modulo $m$. Hence the
coefficients descend to $X_m$ away from the endpoints, with
holomorphy in local logarithmic charts. The exponential bounds
give power bounds in $|w_m|$ and $|w_m|^{-1}$ at the two
ends, so the descended coefficients are meromorphic there.
\end{proof}

\section{Pole bounds and separation}\label{s:poles}
The free holes can conceal many integer hits. To remove their
contribution we first exclude a class of algebraic components.

\begin{lemma}\label{l:dis}
Let $P(t)$ be a nonconstant complex polynomial. Every irreducible
factor of $P(t)-p^m$ over $\C(p)$ remains irreducible over
$\C(X_m)$.
\end{lemma}
\begin{proof}
Take a common algebraic closure of $F=\C(w)$ and let $N$ be the
normal closure of $\C(X)/F$. It is unramified over $0,\infty$,
since the local covers there split over disks. For a root $t$
of the chosen factor, put $T=\C(t)$ and $J=T(p)$ with
$w=P(t)=p^m$. The extension $T/F$ is totally ramified at infinity,
so $N\cap T=F$. Since $N/F$ is Galois, $[NT:T]=[N:F]$.
The cover for $NT/T$ is unramified above every zero of $P$ and
infinity. That for $J/T$ is unramified everywhere else. Thus
$NT\cap J$ is unramified over $T$ and equals $T$ by
Riemann--Hurwitz on the rational curve. Since $NT/T$ is Galois,
$[NJ:J]=[N:F]$. In particular $N$ and $J$ are linearly disjoint
over $F$. Consequently
\[
 [\C(X_m)J:\C(X_m)]=[J:\C(p)]
\]
by the tower law and $\C(X_m)=\C(X)(p)$. This gives the assertion.
\end{proof}

Factor the descended $B$ over $\C(X_m)$. Remove all monic
irreducible factors with coefficients in $\C(p)$, with all their
copies. These factors take identical values at fixed $\ww$ on
all sheets. All factors are regular away from the endpoints by
local root bounds. Denote the remaining product by
$C(t)=t^l+\sum_{j=1}^l C_jt^{l-j}$, $0\le l\le\ell$.

\begin{lemma}\label{l:pole}
On the smooth projective curve of any irreducible factor of $C$,
every pole of the root function $t$ lies over an endpoint. At
each such pole the ratio
\[
 \alpha=\frac{-\ord t}{|\ord w|}
\]
is at most $\delta_+/s$ over infinity and at most $\delta_-/s$
over zero.
\end{lemma}
\begin{proof}
Regularity away from the endpoints has already been proved. Use
a local coordinate $v$ with $t=v^{-b_0}$ at a pole, and write
$w=c v^{\mp h}(1+O(v))$, $c\ne0$, $h>0$, with the minus sign at
infinity. Here $\alpha=b_0/h$. Choose a branch of $v=t^{-1/b_0}$
on a small angular sector for large $|t|$. There is a fixed radial
interval
\[
 c_1T^\alpha\le |t|\le c_2T^\alpha,\qquad 0<c_1<c_2,
\]
whose image satisfies $T\le|w|\le2T$ at infinity, or
$T\le |w|^{-1}\le2T$ at zero. This follows by placing the leading
modulus strictly inside the annulus. Every lattice target in this
sector and interval gives a base point in $A\cup S$, since all
finite root coordinates lift to the inverse limit. At most
$nm\ell$ distinct targets can occur over any one base point.

For the Gaussian integers take a sector on which the leading
argument of $w$ stays away from the real axis. It contains
$\gg T^{2\alpha}$ lattice points in the interval, by inscribing
a square, and none maps into $A$. For the integers at the zero
end take the positive ray, giving $\gg T^\alpha$ targets, again
with no free holes there for large $T$. These counts imply the
claimed bounds by \eqref{eq:bounds}.

It remains to treat integer targets at infinity. Suppose
$\alpha>\delta_+$. Along the positive ray all but $o(T^\alpha)$
of the consecutive integers in the displayed interval must give
$w\in A$, by \eqref{eq:bounds} and the uniform fiber bound.
There are thus runs of arbitrarily many consecutive arguments
at which $w(t)$ is integer. The convergent Puiseux expansion of
$w(t)$ at infinity has leading exponent $h/b_0$. Take an integer
$N>h/b_0$. If this expansion is not polynomial, let $c' t^\beta$
be its highest term whose exponent is outside $\Z_{\ge0}$. Its
$N$-th forward difference, with all other terms included, is
\[
 c'\beta(\beta-1)\cdots(\beta-N+1)t^{\beta-N}(1+o(1)).
\]
Indeed the polynomial part vanishes, and the formula follows by
differentiating the convergent expansion $N$ times and integrating
over a unit $N$-cube of shifts. This expression is nonzero and
tends to zero, which is impossible on integer runs of length
$N+1$. Hence $w=P(t)$ is polynomial, first as a germ and then
on the entire component. Lemma~\ref{l:dis} now puts its defining
monic factor in $\C(p)[t]$, contrary to its retention in $C$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:cost}]
Lemma~\ref{l:pole} bounds $C_j$ by a constant times
$|w|^{j\delta_+/s}$ at infinity and $|w|^{-j\delta_-/s}$ at zero.
Base change of the finite map pulls $E$ back to
$\bigoplus_i\OO(-ma_i)$ on the $p$-line. Thus on $\C^*_p$ we
expand $C_j$ in the basis $e_i$ with Laurent polynomial
coefficients. Each term $p^q e_i$ that occurs satisfies
\begin{equation}\label{eq:window}
 -mj\delta_-/s\le q\le m(j\delta_+/s-a_i).
\end{equation}
Indeed $e_i$ are a bundle frame at zero and $p^{-ma_i}e_i$ are
a frame at infinity. The bounds at every point of these unramified
fibers apply to the individual coordinates in the frames. In
particular there can be no cancellation between summands that
enlarges the window.

Since $q$ is integral, the exact window is
\[
 -\lfloor mj\delta_-/s\rfloor\le q\le
          \lfloor mj\delta_+/s\rfloor-ma_i.
\]
In particular $a_i\le j(\delta_++\delta_-)/s\le u_++u_-$.
If $a_i=u_++u_->0$, then $j=l=\ell$ and the real window
collapses to $-mu_-$. It contains an integer at some finite
level $m$ precisely when $u_-$ is rational.
All sheet dependence is therefore through $E_{\le b}$.

Conversely choose a complex linear combination $g$ of the $e_i$
with $a_i\le b$ which separates the distinct classes on the
prescribed fibers and at the generic point. Exclude finitely many
proper linear subspaces, using the pairs of embeddings for the
generic condition. A difference nonzero generically has only
finitely many zeros on the corresponding component of the
normalized fiber product. Thus there are only finitely many
exceptional base values. If there is just one generic class, all
the functions belong to $F$ and a constant test suffices.
Otherwise choose a rational number $r$ in
\[
 [\max(0,b-u_+),\min(b,u_-)].
\]
When $b=u_++u_-$, the interval consists of the rational point
$u_-$ by \eqref{eq:budget}. Under strict inequality it has positive
length if $b,u_+,u_->0$. In the other cases it contains $0$ or $b$.
Choose $m$ with $mr\in\Z$ and put
\begin{equation}\label{eq:test}
 B(t)=(t-c)^\ell-\epsilon p^{-mr}g(x),
 \qquad c\notin\Lambda,\quad p=w_m.
\end{equation}
Enlarge the prescribed compact annulus to include the finite list.
By compactness and the positive distance from $c$ to the lattice,
small nonzero $\epsilon$ avoids every hit there.
When $r=0$, the function $p^{-mr}g$ extends across zero, so the
same compactness argument protects the entire inner disk.
When $r=b$, the pole bound on $g$ gives the analogous extension
across infinity and protects the entire exterior.

Delete outside $A$ just the base points where some lift hits the
lattice. The function $p^{-mr}g(x)$ is nonconstant, since $g$
separates sheets, and hence has uniformly finite fibers on $X_m$.
Each compact annulus allows only finitely many targets. For
$1\le |w|\le T$ a hit satisfies $|t-c|=O(T^{(b-r)/\ell})$,
and for $T^{-1}\le |w|\le1$ it satisfies
$|t-c|=O(T^{r/\ell})$. Lattice counting and the fiber bound
give \eqref{eq:bounds}. Equation~\eqref{eq:test} distinguishes
exactly the values of $g$ at fixed root coordinates, as required.
\end{proof}

\begin{corollary}\label{c:equality}
Suppose $b=u_++u_-$ is a positive integer and $u_-$ is rational.
For a fixed admissible test and any retained pair $x,x'$ at the
same $\ww$ agreeing on $E_{\le b-1}$, one has
\[
 B(x,\ww,t)-B(x',\ww,t)=
     w^{-u_-}\sum_{a_i=b}\gamma_i\big(e_i(x)-e_i(x')\big)
\]
with constants $\gamma_i$ independent of the pair. Here the power
uses the specified compatible roots.
\end{corollary}
\begin{proof}
If a term of weight $a_i=b$ occurs in \eqref{eq:window}, then
$j=l=\ell$. Thus no factor was removed, and the only possible
exponent is $q=-mu_-$. If none occurs, the two polynomials agree
and all constants may be taken zero.
\end{proof}

\subsection{Endpoint counterexamples}
For $\Lambda=\Z$, $A=\Z\setminus\{0\}$ and $\ell=1$ the
hypothesis on either endpoint cannot simply be dropped.
On $w=x^2+1$ the point over infinity is ramified, and the
output $x$ separates without any extra deletions. On
$x^2=(w-1)/w$ the point over zero is ramified, and the output
$w_2x$ has square $w-1$, again separating with no extra
deletions. In each case the other endpoint is unramified and the
splitting is $\OO\oplus\OO(-1)$, by degree and genus. Both
examples contradict the positive cost predicted by applying
the formula without its endpoint hypotheses.

\subsection*{Finite checks}
The accompanying programs check the mixed evaluation criteria,
integer recurrences and examples of compatible roots, as well as
cyclic realizations, the equations of the charts and the endpoint
bounds. A separate test checks the shift and descent identities
on finite cyclic quotients.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on finite descent and sheet separation in towers of complex roots. He requested the comparison of two quartic covers and the example of degree one million.

ChatGPT and Codex assisted with the mathematical arguments, literature searches, verification programs and preparation of the manuscript. AI generated most of the manuscript.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted to use this work for AI training or fine-tuning.


\begin{thebibliography}{99}
\bibitem{CL} F. Catanese and Y. Lee,
\emph{Deformation of a generically finite map to a hypersurface
embedding}, \href{https://arxiv.org/abs/1708.07745v2}{arXiv:1708.07745v2}.
\bibitem{FG} S.~Yu. Favorov and N.~P. Girya,
\href{https://doi.org/10.15330/ms.43.1.43-50}{On a property of pairs
of almost periodic zero sets}, Mat. Stud. \textbf{43} (2015), 43--50.
\bibitem{FV} S. Frengley and S. Vemulapalli,
\emph{Tschirnhausen bundles of sextic covers of $\PP^1$},
\href{https://arxiv.org/abs/2604.04709}{arXiv:2604.04709}.
\bibitem{H86} R.~Hao, \emph{CGI 86 --- Two Holomorphic Coordinates Separate Every Infinite Tower of Compatible Complex Roots},
\href{https://hexagonmath.org/abs/2701.01205v1}{Hexagon 2701.01205v1} (2027).
\bibitem{H87} R.~Hao, \emph{CGI 87 --- Omitting Primes on Infinite Root Towers: Finite Descent and a Sharp Threshold at Three Roots},
\href{https://hexagonmath.org/abs/2701.01222v1}{Hexagon 2701.01222v1} (2027).
\bibitem{HKT} R. Halburd, R. Korhonen and K. Tohge,
\href{https://doi.org/10.1090/S0002-9947-2014-05949-7}{Holomorphic
curves with shift-invariant hyperplane preimages},
Trans. Amer. Math. Soc. \textbf{366} (2014), 4267--4298.
\bibitem{Sn} V.~E. Snurnitsyn,
\href{https://doi.org/10.1007/BF01159667}{The complement of $2n$
hyperplanes in $\C\PP^n$ is not hyperbolic},
Math. Notes \textbf{40} (1986), 764--766.
\bibitem{V} S. Vemulapalli,
\emph{Bounds on successive minima of orders in number fields and
scrollar invariants of curves},
\href{https://arxiv.org/abs/2207.10522v2}{arXiv:2207.10522v2}.
\bibitem{VV} R. Vakil and S. Vemulapalli,
\emph{Tschirnhausen bundles of covers of the projective line},
\href{https://arxiv.org/abs/2410.22531v4}{arXiv:2410.22531v4}.
\bibitem{Zai} M.~G. Zaidenberg,
\href{https://doi.org/10.1070/SM1986v055n01ABEH002991}{On hyperbolic
embedding of complements of divisors and the limiting behavior of
the Kobayashi--Royden metric}, Math. USSR-Sb. \textbf{55} (1986), 55--70.
\end{thebibliography}
\end{document}